\documentclass{amsart}
\usepackage[margin=1.02in]{geometry}
\usepackage{cmap}
\usepackage{xcolor}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,lmodern,booktabs,microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\fr}[1]{\left\{#1\right\}}

\newcommand{\nuQ}{\nu_Q}
\title[Counting rational survivors]{Counting Rational Survivors in the Reciprocal Mersenne Set\\via Prime Factors of Digit Dependencies}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{19 December 2026 \quad Version 4\quad DOI \href{https://doi.org/10.5281/zenodo.25426188}{10.5281/zenodo.25426188}}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Counting Rational Survivors in the Reciprocal Mersenne Set via Prime Factors of Digit Dependencies},pdfauthor={C. M. Hong}}

\begin{document}

\begin{abstract}
For every fixed $2<\beta<5/2$, we count reduced fractions of denominator at most $Q$ that survive the reciprocal Mersenne subsum test through $(\log_2 Q)^\beta$ steps. The count is asymptotic to the prediction from length, uniformly inside each specified initial cylinder. This holds for even denominators alone and, with a shorter initial prescription, for each denominator $2p$ outside a set of $Q^{o(1)}$ exceptional primes $p\in[Q/2,Q]$. The key estimate counts the distinct products along paths of earlier digit dependencies. Unless there is an even-denominator rational in the subsum set, for every $\epsilon>0$ there are arbitrarily late first rejections at depths $n$ with denominator below $2^{n^{2/5+\epsilon}}$. We give an obstruction to passing from these finite estimates to perpetual survival.
\end{abstract}

\maketitle

\section{Statement and significance}
Let $w_d=(2^d-1)^{-1}$, $T_j=\sum_{d>j}w_d$, $E=T_0$ and $K$ be the set of all Boolean subsums, including the empty sum. At step $d$ a remainder in $[0,T_{d-1}]$ can skip $d$ if it is at most $T_d$ and take $d$ if it is at least $w_d$. The intervening open gap means rejection. Write $K_N$ for the set surviving through step $N$. Since
\[
 T_j=\sum_{k\ge1}\frac{2^{-kj}}{2^k-1}<w_j\quad(j\ge1),
 \qquad T_j=2^{-j}+O(4^{-j}),
\]
the $2^j$ cylinders $[P,P+T_j]$ corresponding to the prefix sums $P=\sum_{d\le j}a_dw_d$, $a_d\in\{0,1\}$, are disjoint. Thus $|K|=1$ and $|K_N|=1+O(2^{-N})$, where bars denote length.

For $Q\ge2$ use either all reduced fractions with $1\le q\le Q$ or just those with $q$ even. Write $F_Q(I)$ for their count in $I$ and $A_Q=F_Q([0,1))$. Both conventions are used separately. Put
\begin{equation}\label{scale}
 M=\log_2 Q,\quad m=\lfloor M/64\rfloor,\quad
 L=\lceil16\log_2 M\rceil,\quad N=\lfloor M^\beta\rfloor
\end{equation}
for fixed $2<\beta<5/2$ and sufficiently large $Q$. All implicit constants may depend on $\beta$.
\begin{theorem}\label{main}
Uniformly over every prefix $P$ of length $m$ and every integer $m\le t\le N$,
\[
 \frac{F_Q(K_t\cap[P,P+T_m])}{A_Q}
 =2^{-m}\big(1+O(m^{-7})\big).
\]
In particular $F_Q(K_N)/F_Q([0,E])=1/E+O(m^{-7})$ in both conventions. The same limit holds at any depth tending to infinity and at most $N$.

There is also an individual denominator assertion. Replace $m$ by $\lfloor M/\log M\rfloor$ and count reduced fractions of denominator exactly $2p$, normalizing by $p-1$. The same cylinder estimate holds simultaneously for all but $Q^{o(1)}$ primes $p\in[Q/2,Q]$.
\end{theorem}

Ringer \cite[Remark 9.11]{Ringer} notes the limiting proportion for fixed depth followed by a second limit. For comparison, counting one interval $I$ at denominator $q$ by M\"obius inversion gives $|I|\varphi(q)+O(\tau(q))$, where $\tau$ counts divisors. Since $\sum_{q\le Q}\tau(q)=O(Q\log Q)$ and $A_Q\asymp Q^2$ under either parity convention, summing over $2^t$ intervals gives a normalized error $O(2^t\log Q/Q)$. This estimate ceases to be useful well before the depths in Theorem~\ref{main}. Lemma~\ref{paths} counts only multiplier products attainable along paths of digit dependencies. No distribution law for individual orbits is assumed.

\begin{corollary}\label{gap}
Let $q_{\rm ev}(n)$ be the smallest even reduced denominator of a rational first rejected at $n$, with value $+\infty$ if none exists. Either $K$ contains an even-denominator rational or for every $\epsilon>0$,
\[
 q_{\rm ev}(n)< 2^{n^{2/5+\epsilon}}\quad\text{for infinitely many }n.
\]
The inequality in the second alternative remains valid if witnesses are required to have denominator twice a prime and to begin with any one fixed finite Boolean word.
\end{corollary}
\begin{proof}
Choose $\beta<5/2$ so close to $5/2$ that $1/\beta<2/5+\epsilon$. Use the individual assertion of Theorem~\ref{main} and the prime number theorem to choose a nonexceptional prime. Extend the given word to length $m$. Since $(p-1)2^{-m}\to\infty$, there is a survivor in the chosen cylinder. In the absence of an even-denominator point in $K$ it has a first rejection $n>N$, whence
$\log_2(2p)\le 1+M< n^{2/5+\epsilon}$ for large $Q$. These depths are unbounded. Every finite subsum has odd denominator, so the first alternative would disprove the universal irrationality assertion in Erd\H{o}s Problem 257 \cite{EP}. The argument does not address the existence of odd-denominator infinite subsums.
\end{proof}

\section{How many distinct multipliers can occur?}
Consider the directed graph on the integers $m<v\le N$, with edges
\[
 v\longrightarrow d=(v+j)/k,\qquad 0\le j<L,\quad k\ge2,
\]
when $d$ is an integer in the graph. All offsets are integers. For a fixed $y$, let $\mathcal R_y$ be the set of products of edge multipliers $k$ along paths starting at $y$, including the empty product. Write
\[
 X=2N/m,\qquad h=\log X,\qquad T=h^2,
\]
with natural logarithms here. Since $\beta$ is fixed, $\log N=O(h)$ and $L=O(h)$.

\begin{lemma}\label{paths}
Uniformly in $y$, $|\mathcal R_y|\le X^{2/3+o(1)}$. For each $r\in\mathcal R_y$, every endpoint $v$ for that product satisfies
\[
 y/r\le v<y/r+L.
\]
\end{lemma}
\begin{proof}
The endpoint assertion follows by induction since $(L+L)/k\le L$. In particular $r<y/(m-L)\le X$ eventually. We may split each multiplier into primes, assigning its offset to the first division and zero to subsequent divisions. Every intermediate index is integral, exceeds $m$ and is less than its predecessor since $m>L$.

Write $r=s p_1\cdots p_t$, where $s$ has only prime factors at most $T$, and the $p_i>T$ are primes with repetitions allowed. Group the products by $S\le s<2S$ for dyadic $S\ge1$, and by $t$. We have $t\le h/(2\log h)$. Denote the size of one group by $D$. We count it twice.

\medskip\noindent\emph{First count, ignoring the path.}
There are at most
\[
 (2S)^{1/2}\prod_{p\le T}(1-p^{-1/2})^{-1}
 \le S^{1/2} X^{o(1)}
\]
choices for $s$, since $\sum_{p\le T}p^{-1/2}=O(\sqrt T/\log T)$ by the elementary prime counting upper bound and partial summation. For the remaining product $b\le X/S$, let $\Omega(b)$ count prime factors with multiplicity. Put $z=h/(\log h)^2$. The weight $z^{\Omega(b)}/b$ is at least $z^t S/X$ on the desired integers. Hence their number is bounded by
\[
 (X/S)z^{-t}\prod_{T<p\le X}(1-z/p)^{-1}.
\]
We have $\log\prod_{T<p\le X}(1-z/p)^{-1}=O(z\log\log X)=o(h)$,
using $\sum_{p\le x}1/p=O(\log\log x)$. Moreover $z^{-t}=h^{-t}X^{o(1)}$ uniformly for our $t$. Thus
\begin{equation}\label{first}
 D\le X^{1+o(1)} S^{-1/2}h^{-t}.
\end{equation}

\noindent\emph{Second count, retaining the path.}
In the order of the divisions a path has the form
\[
 s_0,\ p_1,\ s_1,\ p_2,\ \ldots,\ p_t,\ s_t.
\]
Here each $s_i$ is the product of one run of primes at most $T$, possibly empty. The number of possible ordered tuples of runs, recorded only by their products, is at most
\[
 2S\prod_{p\le T}(1-1/p)^{-(t+1)}
 \le S X^{o(1)},
\]
because $(t+1)\log\log T=o(h)$. This counts all ways to distribute the small factors between the large ones, with no cost for their order within each run.

Fix such a tuple and the large primes already used. Immediately before the next large division the cumulative product $a$ is known. Regardless of the unrecorded order and offsets, the current index lies in $[y/a,y/a+L)$. Consequently the next large prime divides some integer in $[y/a,y/a+2L)$. These $O(L)$ integers, each at most $N+2L$, have at most $O(L\log N)=O(h^2)$ different prime factors in total. We have therefore shown
\begin{equation}\label{second}
 D\le S X^{o(1)} (C h^2)^t=S X^{o(1)}h^{2t}.
\end{equation}
Squaring \eqref{first} and multiplying by \eqref{second} gives $D^3\le X^{2+o(1)}$. The number of groups is $O(h^2)$, which proves the lemma.
\end{proof}

The prime estimates used above follow from $\pi(u)\ll u/\log u$ by partial summation. For completeness, the primes between $n$ and $2n$ divide $\binom{2n}{n}\le 4^n$, giving the required bound on a dyadic interval. Summing the intervals down to $\sqrt u$ and bounding the remaining primes by $\sqrt u$ gives the assertion.

\section{Counting separated digit blocks}
Let $\nuQ$ assign mass $1/A_Q$ to each allowed reduced fraction in $[0,1)$, viewed on the circle. Its periodic extension counts on the real line after normalization. For bounded intervals $I$,
\begin{equation}\label{ordinary}
 A_Q\asymp Q^2,\qquad F_Q(I)/A_Q=|I|+O(Q^{-1}\log Q).
\end{equation}
Indeed the error before division is at most $O(\sum_{q\le Q}\tau(q))$ by M\"obius inversion, also with the parity restriction. For the full count, summing $\varphi(q)=q\sum_{d\mid q}\mu(d)/d$ gives $A_Q=Q^2/(2\zeta(2))+O(Q\log Q)$. For the even count use $\varphi(2q)\ge\varphi(q)$ for $q\le Q/2$.

\begin{lemma}\label{fourier}
For each fixed $C>0$, uniformly for integers $0<|u|\le 2^{CM^{5/2}}$,
\[
 |\widehat{\nu_Q}(u)|\le Q^{-1/4+o(1)} .
\]
\end{lemma}
\begin{proof}
The exponential sum over the reduced residues modulo $q$ equals $\sum_{d\mid(q,u)} d\mu(q/d)$ by inclusion-exclusion. Summing absolute values over either set of denominators gives an upper bound $Q\sum_{d\mid |u|,\ d\le Q}1$. Now
\[
 \sum_{d\mid |u|,\ d\le Q}1\le Q^{3/4}\prod_{p\mid u}(1-p^{-3/4})^{-1}.
\]
At most $O(M^{5/2})$ primes occur. Their product of factors has logarithm bounded by \[ O\bigg(\sum_{1\le j\le C_1 M^{5/2}}j^{-3/4}\bigg)=O(M^{5/8}). \] Divide by $A_Q$.
\end{proof}

\begin{lemma}\label{box}
Let $J\le M^{1-\gamma}$ for any fixed $0<\gamma<1$. For arbitrary circle intervals $I_j$ and integers $0\le b_j\le N+3L$, consider the event
\[
 D=\{x\in[0,1):\ \{2^{b_j}x\}\in I_j\ \text{for all }1\le j\le J\}.
\]
Uniformly, $|\nuQ(D)-|D||\le Q^{-1/5}$ for all sufficiently large $Q$. No disjointness of the digit ranges is needed.
\end{lemma}
\begin{proof}
Use the nonnegative Fej\'er kernel of order $H=\lceil Q\rceil$ on the circle,
\[
 F_H(t)=H^{-1}\left|\sum_{j=0}^{H-1}\exp(2\pi ijt)\right|^2 .
\]
It has mass one, frequencies $|k|<H$ and mass $O(1/(H\delta))$ at distance at least $\delta=Q^{-1/3}$ from zero, by $|\sin\pi t|\ge2\|t\|$ with $\|t\|$ distance to the nearest integer. Convolve the indicators of the intervals enlarged and contracted by $\delta$ at both ends, interpreting degenerate cases as full or empty. Write $g_j^+,g_j^-$ for the results. For $\eta=O(1/(H\delta))$ one has
\[
  g_j^- -\eta\le {\bf1}_{I_j}\le g_j^+ +\eta,
 \qquad 0\le g_j^\pm\le1.
\]
Consequently the products evaluated at $2^{b_j}x$ bound $\mathbf1_D$ above and below with additive error $J\eta$. This follows by telescoping products of factors in $[0,1]$. The two products differ in Lebesgue integral by $O(J\delta)$ by the same argument and invariance under multiplication by $2^{b_j}$.

Each factor has Fourier coefficient sum in absolute value at most $C_0\log(2H)$ by the interval bound $1/(\pi |k|)$ at nonzero frequencies. Each product has coefficient sum at most $(C_0\log(2H))^J$ and frequencies bounded by $JH2^{N+3L}\le 2^{O(M^{5/2})}$. In the difference between its two integrals the constant coefficient cancels, even if many frequency tuples sum to zero. Lemma~\ref{fourier} gives total discrepancy at most
\[
 O(J(\eta+\delta))+(C_0\log(2H))^J Q^{-1/4+o(1)}.
\]
Here $J\log_2(C_0\log(2H))=o(M)$. This proves the claim.
\end{proof}

\section{A local test inside a cylinder}
Fix the chosen prefix $P$ and restrict to $I=[P,P+2^{-m})$. This interval is contained in its cylinder. Under normalized Lebesgue measure on $I$, the fractional part of $2^m x$ is uniform. In particular the digits of $x$ after place $m$ are independent fair bits. Set
\[
 U_y=2^{-L}\lfloor 2^L\{2^{y-1}x\}\rfloor
 \quad (m<y\le N)
\]
using terminating expansions at dyadics. In increasing order of $y$ form
\begin{equation}\label{proxy}
 B_y=\sum_{\substack{m<d<y,\ k\ge2\\ y\le kd<y+L}}
               c_d2^{y-1-kd},\quad
 R_y=\fr{U_y-2^{y-1}P-B_y},\quad c_y=\lfloor 2R_y\rfloor.
\end{equation}
These predicted digits are defined for every input, even past a rejection. Call $y$ bad if the circle distance of $R_y$ to $\{0,1/2\}$ is at most $\rho=4N2^{-L}$.

\begin{lemma}\label{bad}
If there is no bad site, $x$ survives through $N$. For each $y$ the bad event inside $I$ has length $O(2^{-m}N2^{-L})$ and can be written as a disjoint union of $2^{o(M)}$ or fewer events of Lemma~\ref{box}, viewed modulo one.
\end{lemma}
\begin{proof}
Define $r_y=2^{y-1}(x-P-\sum_{m<d<y}c_dw_d)$. Then $r_{m+1}\in[0,1)$. On the circle, $r_y$ differs from $R_y$ by at most
\[
 2^{-L}+\sum_{j\ge L}(y+j)2^{-j-1}
 =(y+L+2)2^{-L}<\rho/2 .
\]
Indeed terms at places less than $y$ are integral after scaling and the omitted level $y+j$ has at most $y+j$ divisors. If $r_y\in[0,1)$ and the site is good, the margin at zero makes the difference an ordinary one. The margin at $1/2$ then implies
\[
 0<r_{y+1}=2r_y-c_y(1+w_y)<1,
\]
since $w_y<\rho$ for $y>m$ and $m$ sufficiently large. Thus the remainder after each step lies in $(0,2^{-y})\subset[0,T_y]$. The trial survives by disjointness of the two possible continuations.

Every dependency of the recursion follows an edge of Lemma~\ref{paths}. Thus it suffices to use
\[
 |\mathcal R_y|\le X^{2/3+o(1)}=M^{2(\beta-1)/3+o(1)}
\]
blocks, including the initial product $1$. This exponent is strictly below one. All digits used by those earlier sites occur strictly before $y$, since $y/2+2L<y$ eventually. Consequently, under Lebesgue measure on $I$, $U_y$ is independent of $B_y$. Conditional on $B_y$, the variable $R_y$ is uniform on a translated grid of step $2^{-L}$. This proves the length bound.

For each $r$ the windows of length $L$ starting at the possible $v$ fit inside a single block of $2L$ bits starting at $\lceil y/r\rceil$. Include $r=1$ for $U_y$. The number of blocks plus one is at most $M^{1-\gamma}$ for some fixed $\gamma>0$. Specifying their contents and requiring $x\in I$ describes an event of Lemma~\ref{box}, since a block starting at $v$ specifies a dyadic interval for $\{2^{v-1}x\}$. The interval $I$ projects injectively to a circle interval. There are at most $2^{2L|\mathcal R_y|}=2^{o(M)}$ assignments. Distinct assignments are disjoint, and inconsistent assignments give the empty set. Once an assignment and the prefix are fixed, the bad-event indicator is determined.
\end{proof}

\begin{proof}[Proof of the averaged assertions of Theorem~\ref{main}]
Combining the two lemmas and summing over at most $N$ sites, the normalized count of points of $I$ having any bad site is at most
\[
 O(2^{-m}N^2 2^{-L}) + N2^{o(M)}Q^{-1/5}
 =O(2^{-m}m^{-8}).
\]
Here $N\le M^{5/2}$, $2^{-L}\le M^{-16}$ and $Q\ge2^{64m}$. The interval $I$ has normalized count $2^{-m}+O(Q^{-1}\log Q)$ by \eqref{ordinary}. The entire cylinder has normalized count at most $2^{-m}+O(4^{-m}+Q^{-1}\log Q)$. This proves the estimate for any intermediate depth. Sum over all $2^m$ prefixes and apply \eqref{ordinary} to $[0,E]$. For depths below $m$, direct interval counting has error $O(2^m Q^{-1}\log Q)$, so their limit is the same when those depths tend to infinity.
\end{proof}

\begin{proof}[Proof of the individual assertion of Theorem~\ref{main}]
Now $m=\lfloor M/\log M\rfloor$. The path and assignment estimates still hold, since $\log X=(\beta-1+o(1))\log M$. We prove the necessary discrepancy estimate for the particular boxes used here. On the circle let $\lambda_p$ be the uniform probability on the reduced fractions with denominator $2p$. The odd residues give a translated grid of $p$ points, from which $1/2$ is removed. Thus at nonzero integral frequencies $u$,
\[
 |\widehat{\lambda_p}(u)|\le {\bf1}_{p\mid u}+1/(p-1).
\]
For $0<|u|\le 2^{O(M^{5/2})}$, at most $O(M^{3/2})$ primes in our interval divide $u$, by taking the logarithm of their product. Consequently the sum of the displayed bounds over primes in the interval is $O(M^{3/2}+1)$.

For any one box $D$ use the two smoothed products $g^\pm$ of Lemma~\ref{box}. Define $e_p(D)$ as the sum over the two signs of
$\left|\int g^\pm\,d(\lambda_p-dx)\right|$, where $dx$ is circle Lebesgue measure. The constant terms cancel. The coefficient bounds and preceding prime sum give
\[
 \sum_{Q/2\le p\le Q,\ p\ \mathrm{prime}} e_p(D)
 \ll (C_0\log(2H))^J(M^{3/2}+1)=Q^{o(1)}.
\]
There are only $2^m N 2^{o(M)}=Q^{o(1)}$ boxes in all the bad-event decompositions for all prefixes together. The same sum over these boxes remains $Q^{o(1)}$. Discard primes with $\sum_D e_p(D)>2^{-m}M^{-10}$, at most $Q^{o(1)}$ of them. The remaining discrepancy cost per box is bounded by $e_p(D)+O(J(\eta+\delta))$. The second term, summed over boxes, is $Q^{-1/3+o(1)}$ for each prime. Ordinary intervals have discrepancy $O(1/p)$ by grid counting. The same union and cylinder bounds as before prove the claim.
\end{proof}

\section{What remains}
The proof pays for the possible digit blocks of one bad site at a time. Counting the possible assignments for all sites simultaneously would lose the estimate. At fixed $Q$ the argument supplies no bound on the union of later rejection events. In particular $1/2$ could be exceptional.

The lower bound that would suffice for a disproof is now explicit. It would be enough to prove $q_{\rm ev}(n)\ge 2^{n^{2/5+\epsilon}}$ for some fixed $\epsilon>0$ for all sufficiently large $n$. A bound only for structured prefixes would require an additional argument covering all actual late witnesses. The surviving prefix in the proof can be specified through $m$, but its structure up to the eventual rejection depth is unknown.

The individual assertion also narrows the denominator family that has to be studied. For $p$ prime let $D(p)$ be the largest \emph{finite} first rejection depth among reduced fractions in $[0,E]$ of denominator $2p$, or zero if none is rejected.
\begin{corollary}\label{primes}
Fix $2<\beta<5/2$ and $\delta>0$. Suppose that for arbitrarily large $Q$ at least $Q^\delta$ primes $p\in[Q/2,Q]$ satisfy
\[
 D(p)\le \lfloor(\log_2 Q)^\beta\rfloor.
\]
Then infinitely many distinct even-denominator rationals lie in $K$.
\end{corollary}
\begin{proof}
At least one of these primes is nonexceptional for large $Q$. Theorem~\ref{main} gives a survivor of denominator $2p$ through the indicated depth. It cannot have a later finite rejection. The denominators are unbounded.
\end{proof}
We have no such bound on $D(p)$. This sufficient condition allows arbitrary behavior at every other denominator.

\subsection*{An alternative to a uniform minimum bound}
Write $F_Q^{\rm ev}$ and $A_Q^{\rm ev}$ for the even convention. For $n> N(Q)$ set
\[
 H_Q(n)=F_Q^{\rm ev}(K_{n-1}\setminus K_n).
\]
These counts are disjoint as $n$ varies. For every finite $Q$, partitioning the surviving rationals by first rejection or perpetual survival gives the exact identity
\[
 F_Q^{\rm ev}(K)= F_Q^{\rm ev}(K_N) - \sum_{n>N} H_Q(n).
\]
The sum has only finitely many nonzero terms for a given $Q$, without a known useful last index. By Theorem~\ref{main}, in the absence of any even-denominator rational in $K$ we must have
\[
 \frac1{A_Q^{\rm ev}}\sum_{n>N} H_Q(n)=1+O(m^{-7}).
\]
It would therefore suffice to bound this ratio by $1-\delta$ for a fixed $\delta>0$ along any unbounded sequence of $Q$. This allows many exceptional gaps. It is stronger in its conclusion than finding a single survivor, since it would yield a positive proportion of permanent survivors along that sequence. The same accounting works in one prescribed cylinder after rescaling by its mass. We have no such bound.

\section{Why the improved count still permits either outcome}
The following comparison tests the information in the counting estimates. It concerns different sequences of weights.

\begin{theorem}\label{flat}
Both assertions of Theorem~\ref{main} hold with the same parameters for any weights
\[
 w'_d=w_d+\delta_d,\qquad |\delta_d|\le b_d=2^{-d^3-10},
\]
using their own prefix sums, tails and cylinders. Within this class, even with every $w'_d$ rational of odd denominator, there are sequences for which every infinite subsum is irrational and sequences for which an infinite subsum has even reduced denominator.
\end{theorem}
\begin{proof}
We have $w_d-T_d\ge(2/3)4^{-d}$ by the geometric expansion, and $\sum_{i\ge d}b_i\le2 b_d$. These inequalities preserve strict separation and positivity. Also $T'_d>2^{-d}$ by the $k=2$ term of the tail expansion and $T'_d=2^{-d}+O(4^{-d})$. Absorb the perturbations through $m$ in the exact prefix $P'$. The remaining error in a scaled remainder or a single scaled subtraction is bounded by
\[
 2^N\sum_{d>m}b_d\le 2^{N+1-(m+1)^3-10}=o(2^{-L}),
\]
since $N=o(m^3)$ in both cases. In the recursion, use $P'$ and the original geometric corrections. The circle error still falls below $\rho/2$, and the extra term $c_y2^y\delta_y$ in a subtraction is smaller in absolute value than the remaining margin. All block and counting arguments then apply unchanged.

For the first construction enumerate the rationals and freeze successively longer initial segments. Before a stage, take the as yet unfrozen weights at their original values. The subsum set is closed with empty interior, since every cylinder splits across a positive gap and its diameter tends to zero. If the rational under consideration lies outside, a finite stage already excludes it. If it has finite support, freeze through that support. Uniqueness will persist.

In the remaining case choose a selected, unfrozen index $d$. The rational lies in a unique level-$d$ cylinder, at positive distance from all the others. Changing $w_d$ by an arbitrarily small amount moves every cylinder selecting $d$ by that amount, with its entire subsum set. The subsums selecting $d$ form a closed nowhere dense set. The shifts avoiding the rational thus contain an open interval arbitrarily near zero. Choose such a shift of odd denominator with magnitude below $b_d$, small enough to avoid the other cylinders. A finite stage now excludes the rational.

To make every exclusion permanent, if its distance from the current subsum set is $a>0$, freeze through an index $j$ with $\sum_{i>j} b_i<a$. All future subsums move from their current values by less than $a$. Always freeze at least one new index, including any changed index. This completes the first construction.

For the second construction choose a rational $x$ of even reduced denominator within $b_1/2$ of $E$. Starting with $e_0=x-E$, choose successively an odd-denominator rational $\delta_d$ within $b_{d+1}/2$ of $e_{d-1}$ and set $e_d=e_{d-1}-\delta_d$. Density permits the choices, $|\delta_d|<b_d$, and $e_d\to0$. The full sum of the new weights is $x$.
\end{proof}

Thus even uniform counts for almost every denominator twice a prime can coexist with universal irrationality of infinite subsums. An infinite argument must distinguish the exact weights from these modifications, or use information beyond these estimates.
\subsection*{Finite checks}
The script \texttt{check\_paths.py} compares all multiplier--endpoint pairs from unrestricted divisions with those obtained using prime divisions alone. The two sets agree at all $6\,180$ starting indices tested across three parameter choices. The three runs include $181\,980$ original edges. Small cutoffs exercise repeated large prime divisions. The script \texttt{check\_counting.py} verifies the reduced-residue identity in $4\,224$ cases. At the illustrative parameters $(m,L,N)=(128,28,1024)$ it checks the input locations at each of the $896$ new sites. Of 32 sampled rational trials, 30 satisfy all the margin tests and pass an independent interval check through the stated depth. An ambiguous site alone is inconclusive. The script checks both a feasible boundary and a true gap as controls. These finite parameters illustrate the recursion separately from the asymptotic choice in \eqref{scale}. The computations do not verify the limiting count.

As a separate check, \texttt{check\_prime\_grids.py} uses outward integer rounding to test all reduced fractions in $[0,E]$ of denominator $2p$ for the 75 primes in $[512,1024]$. Through depth 300, $57\,474$ of $92\,462$ survive. The last observed first rejection is at 13. This says nothing about rejections beyond 300 and gives no upper bound for $D(p)$.
\section*{Computations and attribution}
The question of converting survival to first-rejection denominators arose during an AI-assisted review of an earlier construction using periodic binary words. The stated finite checks are optional. No computation is needed in the proof.

\clearpage
\appendix
\section{Finite scans and minimum first-rejection denominators}
\label{app:scans}
For each $n$ let $q_{\min}(n)$ be the least reduced denominator among all rationals first rejected at $n$. Each gap is open and nonempty, so the minimum exists. Unlike $q_{\rm ev}(n)$ in Corollary~\ref{gap}, this minimum allows either parity. At depth 17 the minimum is 388, less than one third of the minimum at depth 16. At depth 26 it is 24,047.

\subsection*{Direct scans}
The program \texttt{fractions\_scan.py} visits every reduced $p/q$ with $0<p/q<8/5$ in two ranges. To depth $N$ set $H=N+96$ and $S=2^H$. Replace each scaled weight through $H$ and the scaled target by their floors. At step $n$ the target floor minus the floors of the selected terms is $u$. The true scaled remainder lies in $[u-n+1,u+1]$. The scaled tail $ST_n$ lies between the sum of the weight floors from $n+1$ to $H$ and that sum plus $H-n+2$, since $ST_H<2$. Whenever these bounds do not decide the step, the program reconstructs the exact rational remainder, checks the weight exactly and stops with an error if a comparison with the tail remains undecided. An exact hit is a finite sum and survives. The scan omits the interval $[8/5,E]$ and is separate from the full-interval count in Theorem~\ref{main}.

Both scans completed without an undecided step. For $Q=2000$ and $N=64$ there are $1\,946\,541$ targets with $119$ exact hits. Four targets first fail at step 17 and none at steps 18 through 64. For $Q=40$ and $N=400$, 297 of 783 targets fail, 15 are exact hits and 157 even-denominator targets survive. These finite scans give no conclusion about later rejection.

\subsection*{Search by gaps}
At depth $n\ge2$, toggling the first digit translates a gap by one without changing any reduced denominator. It suffices to consider prefixes omitting that digit. At depth one there is just one gap. The search therefore visits $1+\sum_{n=2}^{26}2^{n-2}=33\,554\,432$ gap representatives.

A rational strictly between two Stern--Brocot neighbours $a/b<c/d$ with $bc-ad=1$ has denominator at least $b+d$.  Indeed its numerator-denominator vector is a positive integral combination of the two neighbour vectors.  The mediant achieves this bound.  For an open interval between the neighbours, test the mediant; if it lies outside, replace the appropriate neighbour, keeping the whole interval between them.  The first mediant in the interval has minimum denominator.  Runs of consecutive replacements in one direction can be batched by integer division.  If $b+d$ reaches a current global denominator cap, the interval can be discarded for purposes of finding a strictly smaller denominator.

We apply this search to all gaps $(s+T_n,s+w_n)$, where $s$ is a prefix sum through $n-1$ omitting index 1, with initial cap $2^{n+1}$.  Set $B=90$ and $S=2^B$.  For each weight and tail, calculate its lower fixed-point integer $\lfloor Sw_n\rfloor$ and $\lfloor ST_n\rfloor$.  The latter is certified by the rational lower sum $L_n=\sum_{j=1}^{100}2^{-jn}/(2^j-1)$ and upper sum
\[
 U_n=L_n+\frac{2z^{101}}{1-z},\qquad z=2^{-(n+1)}.
\]
Both have the same integer part after multiplication by $S$ at all tested depths.  Write
\[
P=\sum_{a<n,\,a\ne1}\varepsilon_a\lfloor Sw_a\rfloor,\quad A=\lfloor ST_n\rfloor,\quad H=\lfloor Sw_n\rfloor.
\]  The exact gap is contained in the open outer interval
\[
 ((P+A-1)/S,\ (P+H+n+1)/S).
\]
The search uses these outer intervals, so a lower denominator bound for them is a lower bound for the actual gaps, with the endpoint correction below.

A candidate from an outer interval may be the rational upper endpoint itself or just above it.  If a candidate $p/q$ is in the uncertainty strip at the upper endpoint, compare it exactly with $s+w_n$ using integer arithmetic.  When $p/q\ge s+w_n$, trim the outer upper endpoint to $\lfloor Sp/q\rfloor/S$ and repeat.  This discards no genuine fraction below the current cap: any other such fraction is separated from $p/q$ by at least the reciprocal square of the cap, whereas the discarded strip has width at most $(n+2)/S$.  For $n\le26$ the latter is strictly smaller, since the cap is at most $2^{27}$.  A candidate near the lower endpoint is not discarded by an unverified comparison.  Instead, the final global minimum is accepted only if it is certified inside its true gap by exact rational comparisons, including $s+U_n<p/q$.  This check succeeded at every tested depth.  All fixed-point products in the search fit in unsigned 128-bit integers; the exact upper-endpoint comparison uses arbitrary precision.  The supplied code also reconstructs the minimizing prefix and checks the witness with Python rational arithmetic.

\subsection*{Minimum denominators and witnesses}
\begin{center}\small
\begin{tabular}{rrrrrr}
\toprule
$n$ & $q_{\min}(n)$ & witness & $n$ & $q_{\min}(n)$ & witness\\
\midrule
1 & 3 & $2/3$ & 14 & 288 & $53/288$\\
2 & 7 & $2/7$ & 15 & 1579 & $701/1579$\\
3 & 15 & $2/15$ & 16 & 1177 & $189/1177$\\
4 & 24 & $5/24$ & 17 & 388 & $189/388$\\
5 & 29 & $7/29$ & 18 & 4103 & $387/4103$\\
6 & 22 & $13/22$ & 19 & 4627 & $1913/4627$\\
7 & 23 & $5/23$ & 20 & 6866 & $3481/6866$\\
8 & 89 & $35/89$ & 21 & 14762 & $7559/14762$\\
9 & 71 & $8/71$ & 22 & 9713 & $4306/9713$\\
10 & 211 & $121/211$ & 23 & 8551 & $5058/8551$\\
11 & 291 & $46/291$ & 24 & 12941 & $2378/12941$\\
12 & 183 & $46/183$ & 25 & 35779 & $3128/35779$\\
13 & 355 & $179/355$ & 26 & 24047 & $13859/24047$\\
\bottomrule
\end{tabular}
\end{center}
\noindent Run \texttt{python3 fractions\_scan.py} for the two scans and \texttt{python3 qmin.py 26} for the table. The latter calls a C++17 program linked against GMP. The supplied CSV includes the prefix mask and number of gaps checked at each depth.

\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}